\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,microtype,booktabs,array,tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Sharp Separator Constant in Simon's Inequality for the Potts and Random-Cluster Models is q\string^(k-1)/k for Every Real q > 2},
  pdfauthor={Ian D'Ambrosio}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\conn}{\leftrightarrow}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Z}{\mathcal{Z}}
\newcommand{\fk}{\phi}

\title{The Sharp Separator Constant in Simon's Inequality for the Potts and Random-Cluster Models is \texorpdfstring{$q^{k-1}/k$}{q\string^(k-1)/k} for Every Real \texorpdfstring{$q>2$}{q > 2}}
\author{Ian D'Ambrosio\\ Nth Research Collective}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $G=(V,E)$ be a finite undirected multigraph with nonnegative finite edge weights, let $x,y\in V$ be distinct, and let $W\subseteq V\setminus\{x,y\}$ be a set of $k\ge 1$ vertices meeting every $x$--$y$ path.
For every real cluster weight $q>2$, we prove that the least universal constant $C_q(k)$ such that the random-cluster connection probability satisfies $\tau_G(x,y)\le C_q(k)\sum_{w\in W}\tau_G(x,w)\tau_G(w,y)$ is $C_q(k)=q^{k-1}/k$.
This answers Grimmett's 2014 Open Problem~4 (\emph{The Potts and random-cluster models}, arXiv:1412.2522) in sharp form: no finite constant depending only on $q$ suffices, and the coefficient-one extension of Simon's Ising inequality fails for every $q>2$ and $k\ge 2$.
Sharpness persists on finite simple bipartite graphs of arbitrarily large girth, both for any prescribed uniform edge weight $v>0$ and with maximum degree at most three when the uniform weight may depend on the graph.
When one correlation is restricted to a subgraph $G_1$ on one side of $W$ together with $W$ (a vertex-separator Lieb-type inequality), the sharp constant for $q>2$ is $C_q^{\mathrm{L}}(k)=\max\{q^{k-1}/k,q^{k-2}\}$, whereas at $q=2$ both constants equal~$1$.
The upper bounds follow from two successive cluster explorations and wiring tilts; the lower bounds follow from gluing two copies of a complete-graph terminal gadget due to Goldberg and Jerrum, for which we give a self-contained proof.
We also exhibit two explicit finite counterexamples to coefficient~$1$: the four-cycle at $q=9,v=1$ with ratio $12788/12769>1$ and a $4{,}804$-vertex uniform graph at $q=3,v=1/872$ with ratio in $(1.00320159593247129548,1.00320159593247129549)$, both machine-checked for strict failure of coefficient~$1$ in Lean~4 from first principles (with the Lean~4 modules and pinned toolchain bundled in the accompanying release package).
Finally, for $1\le q\le 2$ (Grimmett's Open Problem~3), we prove a deletion-credit inequality giving coefficient~$1$ whenever one side is a tree of two-terminal networks, together with exact finite-radius extremality of wired trees under a degree constraint.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

On a finite undirected multigraph $G=(V,E)$ (allowing loops and parallel edges unless restricted to simple graphs), the free Fortuin--Kasteleyn random-cluster measure with real cluster weight $q\ge 1$ and finite edge weights $0\le v_e<\infty$ ($e\in E$) assigns to each open edge subset $A\subseteq E$ the probability
\[
 \fk_G(A)=\frac{1}{\Z_G}\,q^{c(A)}\prod_{e\in A}v_e,
 \qquad
 \Z_G=\sum_{A\subseteq E}q^{c(A)}\prod_{e\in A}v_e,
\]
where $c(A)$ is the number of connected components of $(V,A)$, counting isolated vertices.
Write $\tau_G(u,w)=\fk_G(u\conn w)$ for the probability that $u$ and $w$ lie in the same connected component of $(V,A)$, omitting the subscript $G$ when the graph is clear.
For integer $q\ge 2$, the zero-field ferromagnetic $q$-state Potts model assigns to each spin coloring $\sigma:V\to[q]$ the weight $\prod_{uv\in E}(1+v_{uv}\ind_{\sigma_u=\sigma_v})$.
Expanding this product over edge subsets $A\subseteq E$ and summing over $\sigma$ yields the same partition function $\Z_G$, and shows that one may sample $\sigma$ by first drawing $A\sim\fk_G$ and then assigning each connected component of $(V,A)$ an independent uniform color in $[q]$.
Hence
\begin{equation}\label{eq:potts-fk}
 \tau_G(u,w)=\frac{q\,\Prob(\sigma_u=\sigma_w)-1}{q-1},
\end{equation}
which agrees with the standard spin-spin correlation $\E[\sigma_u\sigma_w]$ of the ferromagnetic Ising model at $q=2$.

Let $x,y\in V$ be distinct vertices, and let $W\subseteq V\setminus\{x,y\}$ be a separating set of size $k=|W|\ge 1$, meaning that every path in $G$ from $x$ to $y$ contains at least one vertex of $W$.
Define $C_q(k)$ as the smallest constant such that
\begin{equation}\label{eq:simon}
 \tau_G(x,y)\le C_q(k)\sum_{w\in W}\tau_G(x,w)\tau_G(w,y)
\end{equation}
holds for every finite undirected multigraph $G$, all finite edge weights $v_e\ge 0$, and every $k$-vertex separator $W$ of $x$ and $y$.
Simon~\cite{Simon} proved $C_2(k)=1$ for the ferromagnetic Ising model, and Lieb~\cite{Lieb} refined the inequality by restricting the first factor on the right-hand side to the subgraph on the $x$-side of $W$.
In his 2014 survey \emph{The Potts and random-cluster models}~\cite[\S1.9, Problem~4]{Gr}, Grimmett asked for a version of Simon's inequality (his Theorem~1.6.3) for Potts models with $q\ge 3$.
The companion question~\cite[\S1.9, Problem~3]{Gr} asks for a version of Simon's inequality for the random-cluster model with $q\in[1,2]$ (where the endpoints $q=1$ and $q=2$ have coefficient~$1$); Section~\ref{sec:interval} addresses partial ranges and exact finite-radius bounds for $1\le q\le 2$.

\begin{theorem}[Sharp separator constant for $q>2$]\label{thm:main}
For every real $q>2$ and every integer $k\ge 1$,
\[
 C_q(k)=\frac{q^{k-1}}{k}.
\]
The same sharp constant holds when $G$ is restricted to finite simple bipartite graphs of any prescribed minimum girth $g\ge 3$, under either of the following additional constraints:
\begin{enumerate}
\item All edges share a single preassigned uniform weight $v>0$.
\item The maximum degree satisfies $\Delta(G)\le 3$ and all edges share a common weight $v=v(G)>0$ allowed to depend on the graph.
\end{enumerate}
For every real $q\ge 1$ and $k\ge 1$, one has the upper bound $C_q(k)\le\max\{1,q^{k-1}/k\}$; in particular, $C_q(k)=1$ whenever $q^{k-1}\le k$.
At $q=2$, one has $C_2(k)=1$ for every $k\ge 1$.
\end{theorem}

Theorem~\ref{thm:main} shows that $q\mapsto C_q(k)$ jumps discontinuously at $q=2$ for every $k\ge 3$ (from $1$ to $2^{k-1}/k$), and grows exponentially in $k$ for every fixed $q>2$.
The theorem governs all finite graphs with free boundary conditions; stronger inequalities may still hold on fixed lattices or under special boundary conditions (for comparison, Panis and Schapira~\cite[footnote~1]{PS} noted qualitatively that the infinite-volume Simon--Lieb finite-size criterion cannot hold for the free measure of the two-dimensional random-cluster model with $q>4$ because exponential decay fails to be an open property there, without treating $2<q\le 4$, finite counterexamples, or universal separator constants).

\paragraph{A small obstruction: $C_4$ at $q=9, v=1$.}
Before developing the general proofs, we exhibit the smallest failure of coefficient~$1$ in~\eqref{eq:simon}.
Take the four-cycle $C_4$ on vertices $\{0,1,2,3\}$ with edges $\{01,12,23,30\}$, opposite terminals $x=0$ and $y=2$, separator $W=\{1,3\}$ ($k=2$), cluster weight $q=9$, and uniform edge weight $v=1$ (Figure~\ref{fig:gadgets}, left).
Grouping the $2^4=16$ edge subsets by cardinality gives
\[
 \Z_{C_4}=9^4+4\cdot 9^3+6\cdot 9^2+4\cdot 9+9=10008.
\]
Opposite vertices $0$ and $2$ are connected by two $2$-edge paths, all four $3$-edge sets, and the full edge set, giving connecting weight $2\cdot 9^2+4\cdot 9+9=207$.
Adjacent vertices $0$ and $1$ are connected by one $1$-edge set, three $2$-edge sets, all four $3$-edge sets, and the full edge set, giving connecting weight $9^3+3\cdot 9^2+4\cdot 9+9=1017$.
Therefore
\[
 \tau_{C_4}(0,2)=\frac{207}{10008}=\frac{23}{1112},\qquad
 \tau_{C_4}(0,w)=\tau_{C_4}(w,2)=\frac{1017}{10008}=\frac{113}{1112}\quad(w\in W),
\]
and the Simon ratio strictly exceeds~$1$:
\[
 \frac{\tau_{C_4}(0,2)}{\sum_{w\in W}\tau_{C_4}(0,w)\tau_{C_4}(w,2)}
 =\frac{23/1112}{2\cdot(113/1112)^2}
 =\frac{12788}{12769}>1.
\]
Section~\ref{sec:three} constructs an explicit $4{,}804$-vertex uniform graph showing strict failure at $q=3$ as well.
Both finite counterexamples are machine-checked from first principles in Lean~4 (Section~\ref{sec:verify}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Stealth,
  term/.style={circle,draw,fill=black!10,minimum size=6.5mm,inner sep=1pt,font=\small},
  sep/.style={circle,draw,thick,fill=white,minimum size=6.5mm,inner sep=1pt,font=\small},
  box/.style={draw,rounded corners=3pt,minimum width=2.0cm,minimum height=1.45cm,align=center,font=\small}
]
  \node[term] (x0) at (0,0) {$0$};
  \node[sep]  (w1) at (1.45,1.2) {$1$};
  \node[sep]  (w3) at (1.45,-1.2) {$3$};
  \node[term] (y2) at (2.9,0) {$2$};

  \draw[thick] (x0) -- (w1) -- (y2) -- (w3) -- (x0);
  \node[left=3pt of x0,font=\small] {$x$};
  \node[right=3pt of y2,font=\small] {$y$};
  \draw[dashed,rounded corners=6pt] (0.9,-1.75) rectangle (2.0,1.75);
  \node[above=2pt of w1,yshift=14pt,font=\footnotesize] {$W=\{1,3\}$};
  \node[align=center,font=\footnotesize] at (1.45,-2.35)
    {(a) $C_4$ at $q=9$, $v=1$:\\[3pt] Simon ratio $= 12788/12769 > 1$};

  \begin{scope}[xshift=5.55cm]
    \node[term] (gx) at (0,0) {$x$};
    \node[box]  (Lbox) at (1.95,0) {Left copy\\$K_n$ gadget};
    \node[sep]  (gw1) at (4.15,1.25) {$w_1$};
    \node[sep]  (gw2) at (4.15,0.0) {$w_2$};
    \node[font=\footnotesize] at (4.15,-0.60) {$\vdots$};
    \node[sep]  (gwk) at (4.15,-1.25) {$w_k$};
    \node[box]  (Rbox) at (6.35,0) {Right copy\\$K_n$ gadget};
    \node[term] (gy) at (8.3,0) {$y$};

    \draw[thick] (gx) -- (Lbox.west);
    \draw[thick] (Lbox.east) -- (gw1.west);
    \draw[thick] (Lbox.east) -- (gw2.west);
    \draw[thick] (Lbox.east) -- (gwk.west);
    \draw[thick] (gw1.east) -- (Rbox.west);
    \draw[thick] (gw2.east) -- (Rbox.west);
    \draw[thick] (gwk.east) -- (Rbox.west);
    \draw[thick] (Rbox.east) -- (gy);

    \draw[dashed,rounded corners=6pt] (3.6,-1.8) rectangle (4.7,1.8);
    \node[font=\footnotesize] at (4.15,2.05) {$W$ ($|W|=k$)};
    \node[align=center,font=\footnotesize] at (4.15,-2.35)
      {(b) Gluing two copies along $W$: both active $\Rightarrow$ tilt $q^{k-1}$\\[3pt]
       ($k=2$, $n=2400$, $v=1/872$ gives $q=3$ ratio $>1.00320159$)};
  \end{scope}
\end{tikzpicture}
\caption{Finite obstructions and the extremal mechanism. (a)~The four-cycle $C_4$ at $q=9,v=1$ violates coefficient~$1$. (b)~Gluing two copies of an all-or-nothing terminal gadget along $W$ multiplies the joint active weight by $q^{k-1}$, driving the correlation ratio to $q^{k-1}/k$ as the single-copy activation probability $p\downarrow 0$.}
\label{fig:gadgets}
\end{figure}

\paragraph{Central idea and paper roadmap.}
One mechanism explains both the upper bound and the matching lower bound in Theorem~\ref{thm:main}.
When we explore the cluster $B$ of $x$ on the $x$-side of $W$, conditioning on $B$ wires its boundary $U=B\cap W$ into a single vertex in the remaining graph $H$.
Wiring $U$ tilts the free law on $H$ by $F_U=q^{|U|-b_U}$, where $b_U$ counts components of $H$ meeting $U$.
When the cluster $D$ of $y$ in $H$ meets $U$ in $j=|D\cap U|\ge 1$ vertices, the conditional tilt is bounded by $q^{j-1}\E_H[F_U]$, producing the per-vertex factor $q^{j-1}/j\le M_q(k)=\max_{1\le j\le k}q^{j-1}/j$.
Conversely, if two independent copies of a terminal gadget each connect all of their $k+1$ terminals with small probability $p$ and leave them isolated with probability $1-p$, gluing the copies along $W$ multiplies the joint active state by $q^{k-1}$ while leaving the three other states untilted; letting $p\downarrow 0$ drives the ratio in~\eqref{eq:simon} to $q^{k-1}/k$.

The sections assemble the proof as follows:
\begin{itemize}
\item \textbf{Section~\ref{sec:upper} (Upper bound and $q=2$):} Proves the wiring tilt bound (Lemma~\ref{lem:wire}), deduces the upper bound $C_q(k)\le\max\{1,q^{k-1}/k\}$ in Theorem~\ref{thm:main}, and gives a self-contained random-current proof of $C_2(k)=1$.
\item \textbf{Section~\ref{sec:sharpness} (Gluing two gadgets):} Isolates the all-or-nothing terminal property (Lemma~\ref{lem:gadget}) and deduces the general lower bound $C_q(k)\ge q^{k-1}/k$ for all $q>2$.
\item \textbf{Section~\ref{sec:clique} (Self-contained clique gadget):} Proves a component-size gap on $K_n$ for real $q>2$ (Lemma~\ref{lem:gap}) and uses it to prove Lemma~\ref{lem:gadget} without invoking a full mean-field phase-transition theorem.
\item \textbf{Section~\ref{sec:sparse} (Uniform weights and degree three):} Uses two-terminal series--parallel reductions and vertex-splitting port paths to preserve sharpness on simple bipartite graphs of arbitrary girth under constraints~(1) and~(2) of Theorem~\ref{thm:main}.
\item \textbf{Section~\ref{sec:restricted} (Restricted-side Lieb constant):} Determines the sharp constant $C_q^{\mathrm{L}}(k)=\max\{q^{k-1}/k,q^{k-2}\}$ for $q>2$ and $C_2^{\mathrm{L}}(k)=1$ (Theorem~\ref{thm:left}).
\item \textbf{Section~\ref{sec:interval} (The interval $1\le q\le 2$):} Proves the deletion-credit bound and tree-of-networks separator inequality with coefficient~$1$ (Theorem~\ref{thm:recur}), the parallel-transmissivity recursion (Lemma~\ref{lem:parallel}), and exact finite-radius extremality of wired trees with explicit critical constants (Theorem~\ref{thm:decay}).
\item \textbf{Section~\ref{sec:three} (Explicit $q=3$ witness and verification):} Certifies the $4{,}804$-vertex uniform graph at $q=3,v=1/872$ and summarizes the Python and Lean~4 verifications.
\end{itemize}

Table~\ref{tab:notation} collects the principal symbols used throughout the paper.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}lp{11.6cm}@{}}
\toprule
Symbol & Meaning (with defining location) \\
\midrule
$G=(V,E)$, $v_e$, $q$ & Finite undirected multigraph, edge weights $v_e\ge 0$, cluster weight $q\ge 1$ (\S\ref{sec:intro}) \\
$\fk_G$, $\Z_G$, $c(A)$ & Free random-cluster law, partition function, component count including isolated vertices (\S\ref{sec:intro}) \\
$\tau_G(u,w)$ & Connection probability $\fk_G(u\conn w)$, equal to $(q\Prob(\sigma_u=\sigma_w)-1)/(q-1)$ for integer $q\ge 2$ (\S\ref{sec:intro}) \\
$W$, $k=|W|$ & Vertex separator $W\subseteq V\setminus\{x,y\}$ meeting every $x$--$y$ path (\S\ref{sec:intro}) \\
$C_q(k)$, $C_q^{\mathrm{L}}(k)$ & Sharp universal separator constant in~\eqref{eq:simon} and restricted-side constant in~\eqref{eq:restricted} (\S\ref{sec:intro}, \S\ref{sec:restricted}) \\
$b_U$, $F_U$, $M_q(k)$ & Components meeting $U$, wiring tilt $q^{|U|-b_U}$, and $\max_{1\le j\le k}q^{j-1}/j$ (\S\ref{sec:upper}) \\
$t_e$, $r(v)$, $\oplus$ & Edge transmissivity $v_e/(q+v_e)$ and parallel law $(a+b+(q-2)ab)/(1+(q-1)ab)$ (\S\ref{sec:sparse}, \S\ref{sec:interval}) \\
\bottomrule
\end{tabular}
\caption{Summary of notation used across sections.}
\label{tab:notation}
\end{table}

\section{Upper bound by two cluster explorations}\label{sec:upper}

We rely on two elementary properties of $\fk_G$ for $q\ge 1$.
First, deleting edges or reducing edge weights makes increasing events less likely (monotonicity).
Indeed, given all edges other than $e$, the conditional probability that $e$ is open is $v_e/(1+v_e)$ if its endpoints are already connected by the remaining open edges and $v_e/(q+v_e)$ otherwise.
Because $q\ge 1$, both expressions are nondecreasing in the conditioning configuration and in $v_e$.
To compare two weight vectors $v\le v'$, start two edge-set Markov chains empty and update the edges cyclically using common independent $\mathrm{Uniform}[0,1]$ variables and these conditional opening probabilities.
Every update preserves coordinatewise order and leaves its target random-cluster law invariant.
In each full sweep, with probability at least $\prod_{e\in E}(1+v'_e)^{-1}>0$, all edges in both chains are forced closed regardless of their starting states, because all weights are finite.
Coupling simultaneously with chains started at stationarity forces coalescence almost surely and yields convergence to the stationary laws, establishing stochastic domination.
Edge deletion is the special case $v_e=0$.

Second, conditioned on the vertex set $D$ of the open cluster of a fixed vertex in a graph, the configuration on the remaining graph $G-D$ carries its free random-cluster law: every edge crossing between $D$ and $V\setminus D$ is closed, and the weights factor over the internal edges of $D$ and the edges of $G-D$.

For a vertex subset $U$ in a graph $H$, let $b_U$ be the number of open connected components of $H$ meeting $U$, and set $F_U=q^{|U|-b_U}$ (with $F_\varnothing=1$).
Identifying all vertices of a nonempty set $U$ into a single vertex (wiring $U$) merges the $b_U$ components meeting $U$ into one, reducing the component count by $b_U-1$.
Multiplying by the configuration-independent constant $q^{|U|-1}$ shows that the wired random-cluster law on edge sets of $H$ is the free law $\fk_H$ tilted by $F_U/\E_H[F_U]$, where $\E_H$ denotes expectation under $\fk_H$.

\begin{lemma}[Wiring tilt bound]\label{lem:wire}
Let $q\ge 1$, let $H$ be a finite multigraph, and let $U\subseteq V(H)$ and $y\in V(H)\setminus U$ satisfy $1\le |U|\le k$.
Under the law on $H$ with $U$ wired, the probability that $y$ connects to $U$ is at most
\[
 M_q(k)\sum_{w\in U}\tau_H(w,y),\qquad
 M_q(k)=\max_{1\le j\le k}\frac{q^{j-1}}{j}.
\]
\end{lemma}

\begin{proof}
Under the free law $\fk_H$, let $D$ be the vertex set of the open cluster of $y$, and let $j=|D\cap U|$.
The event $\{y\conn U\}$ is $\{j\ge 1\}$ and is unchanged by wiring $U$.
When $j\ge 1$, the cluster $D$ accounts for one component meeting $U$ and absorbs all $j$ vertices of $D\cap U$, while the remaining components meeting $U$ are precisely those of $H-D$ meeting $U\setminus D$.
Hence $b_U=1+b_{U\setminus D}(H-D)$ and $|U|-b_U=(j-1)+(|U\setminus D|-b_{U\setminus D}(H-D))$, so conditioning on $D$ gives
\[
 \E_H[F_U\mid D]
 =q^{j-1}\E_{H-D}[F_{U\setminus D}]
 \le q^{j-1}\E_H[F_U].
\]
To justify the inequality, restore the vertices of $D$ as isolated vertices (which leaves $\E_{H-D}[F_{U\setminus D}]$ unchanged), then restore the deleted edges of $H$.
Because opening an edge cannot increase $b_{U\setminus D}$, the function $F_{U\setminus D}$ is increasing in the open edge set, so monotonicity yields $\E_{H-D}[F_{U\setminus D}]\le\E_H[F_{U\setminus D}]$.
Finally, enlarging the marked set from $U\setminus D$ to $U$ increases the size of the marked set by $1$ per added vertex while increasing the number of meeting components by at most $1$ per added vertex, so $F_{U\setminus D}\le F_U$ pointwise.

Therefore the wired probability that $y$ meets $U$ equals
\[
 \frac{\E_H[\ind_{j\ge 1}\,F_U]}{\E_H[F_U]}
 =\frac{\E_H\bigl[\ind_{j\ge 1}\,\E_H[F_U\mid D]\bigr]}{\E_H[F_U]}
 \le \E_H[\ind_{j\ge 1}\,q^{j-1}]
 \le M_q(k)\,\E_H[j]
 =M_q(k)\sum_{w\in U}\tau_H(w,y),
\]
using $1\le j\le |U|\le k$ on $\{j\ge 1\}$.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
Let $L$ be the connected component of $x$ in $G-W$, and set $R=V\setminus(L\cup W)$.
Then $V=L\sqcup W\sqcup R$ with $x\in L$, $y\in R$ (since $W$ separates $x$ from $y$), and no edge between $L$ and $R$.
Let $E_1\subseteq E$ consist of all edges with at least one endpoint in $L$ (thus $E_1$ contains all $L$--$L$ and $L$--$W$ edges, and no $W$--$W$, $W$--$R$, or $R$--$R$ edges).

In a sample $A\sim\fk_G$, let $B$ be the vertex set reachable from $x$ using edges of $A\cap E_1$, and set $U=B\cap W$.
If $U=\varnothing$, then $B\subseteq L$ and no open $x$--$y$ path can exit $L$, so $\fk_G(x\conn y\mid B)=0$.
Otherwise $1\le |U|\le k$.
Form the subgraph $H$ by deleting the vertices $B\cap L$ together with all edges of $E_1$ incident to $B$; in particular $V(H)=V\setminus(B\cap L)\supseteq U\cup W\cup R$, and $E(H)$ retains every $W$--$W$, $W$--$R$, and $R$--$R$ edge.

Conditioned on $B$, the event that $x$ has $E_1$-cluster $B$ imposes exactly two constraints on $A$: the edges of $A\cap E_1$ with both endpoints in $B$ connect all vertices of $B$, and all edges of $E_1$ between $B$ and $V\setminus B$ are closed.
Because $E(H)$ contains no edge incident to $B\cap L$, for every connecting choice of internal $B$-edges in $E_1$ and every configuration $A_H\subseteq E(H)$, the total component count of $A$ in $G$ equals the component count of $A_H$ in $H$ with $U$ wired.
Summing over the internal $B$-edges factors out a constant independent of $A_H$, so the conditional law of $A_H$ given $B$ is exactly the wired law of Lemma~\ref{lem:wire} on $H$, and $\{x\conn y\}$ coincides with $\{y\conn U\text{ in }A_H\}$.
Applying Lemma~\ref{lem:wire} and then deletion monotonicity from $H$ to $G$ yields
\[
 \fk_G(x\conn y\mid B)
 \le M_q(k)\sum_{w\in U}\tau_H(w,y)
 \le M_q(k)\sum_{w\in U}\tau_G(w,y).
\]
Taking expectation over $B$ and using $\fk_G(w\in U)\le\tau_G(x,w)$ gives
\[
 \tau_G(x,y)\le M_q(k)\sum_{w\in W}\tau_G(x,w)\tau_G(w,y).
\]
For $q\ge 1$, the successive ratios $(q^j/(j+1))/(q^{j-1}/j)=qj/(j+1)$ increase strictly with $j$, so $j\mapsto q^{j-1}/j$ achieves its maximum on $\{1,\dots,k\}$ at an endpoint: $M_q(k)=\max\{1,q^{k-1}/k\}$.
When $q>2$, $qj/(j+1)>2j/(j+1)\ge 1$ for every $j\ge 1$, so $M_q(k)=q^{k-1}/k$.
Finally, a path $x$--$w_1$--$y$ of length two padded with $k-1$ isolated vertices in $W$ has independent edge states and attains ratio~$1$ for every $q\ge 1$, proving $C_q(k)\ge 1$ and hence $C_q(k)=1$ whenever $q^{k-1}\le k$.
\end{proof}

\paragraph{The Ising endpoint ($q=2$).}
For completeness we include a short self-contained proof of $C_2(k)=1$ via random currents.
Set $J_e=\frac{1}{2}\log(1+v_e)\ge 0$ for each $e\in E$, so that $e^{J_e\sigma_u\sigma_v}=e^{-J_e}(1+v_e\ind_{\sigma_u=\sigma_v})$ for spins $\sigma_u,\sigma_v\in\{\pm 1\}$.
Assign each multigraph edge-multiplicity vector $n\in\mathbb{Z}_{\ge 0}^E$ the weight $a(n)=\prod_{e\in E}J_e^{n_e}/n_e!$, and let $T_S$ be the sum of $a(n)$ over all $n$ whose set of odd-degree vertices (its source set $\partial n$) equals $S$.
Expanding $\prod_{uv\in E}e^{J_{uv}\sigma_u\sigma_v}$ in powers of $J_e$ and summing over $\sigma\in\{\pm 1\}^V$ yields $\tau_G(x,y)=T_{\{x,y\}}/T_\varnothing$.

For any pair of currents $(n_1,n_2)$ with fixed sum $m=n_1+n_2$, view the $m_e$ copies of each edge $e$ as labeled and distinct; choosing $n_{1,e}$ of them red and $n_{2,e}$ blue produces $\prod_e\binom{m_e}{n_{1,e}}$ colorings of weight $a(m)$ each, matching $a(n_1)a(n_2)=a(m)\prod_e\binom{m_e}{n_{1,e}}$.
Whenever $\partial n_1=\{x,y\}$ and $\partial n_2=\varnothing$, every connected component of the red multigraph has an even number of odd-degree vertices, so $x$ and $y$ lie in the same component of $\mathrm{supp}(m)$.
Choose a simple $x$--$y$ path $\gamma(m)$ in $\mathrm{supp}(m)$ deterministically as a function of $m$, and select a vertex $w=w(m)\in W$ on $\gamma(m)$.
Along the $w$--$y$ segment of $\gamma(m)$, toggle the color (red $\leftrightarrow$ blue) of the first labeled copy of each edge.
This preserves $m$ (so $m$ recovers $\gamma(m)$ and $w(m)$ and the toggle is its own inverse), while changing the red and blue source sets to $\{x,w\}$ and $\{w,y\}$, respectively.
Hence the map is an injection from valid splits for $(\{x,y\},\varnothing)$ into the disjoint union over $w\in W$ of valid splits for $(\{x,w\},\{w,y\})$ with the same weight $a(m)$.
Summing over $m$ gives $T_{\{x,y\}}T_\varnothing\le\sum_{w\in W}T_{\{x,w\}}T_{\{w,y\}}$, i.e., $C_2(k)\le 1$.
Together with the length-two path example, $C_2(k)=1$.

\section{Sharpness by gluing two copies}\label{sec:sharpness}

To match the upper bound $q^{k-1}/k$ for every real $q>2$, we isolate a single qualitative terminal-partition property based on the ferromagnetic hyperedge gadget of Goldberg and Jerrum~\cite[\S4]{GJ}.
Section~\ref{sec:clique} proves Lemma~\ref{lem:gadget} from first principles.

\begin{lemma}[All-or-nothing terminal gadget]\label{lem:gadget}
Fix real $q>2$, an integer $t\ge 2$, and $0<p<1$.
There exists a sequence of finite simple graphs with $t$ marked terminals and no edges between the terminals whose free random-cluster connectivity partitions on the $t$ terminals converge in law to the one-block partition with probability $p$ and the all-singleton partition with probability $1-p$.
\end{lemma}

\begin{proof}[Deduction of the lower bound $C_q(k)\ge q^{k-1}/k$ from Lemma~\ref{lem:gadget}]
Take two disjoint copies of the $m$-th graph from Lemma~\ref{lem:gadget} with $t=k+1$, marking the first copy's terminals by $\{x\}\cup W$ and the second copy's terminals by $\{y\}\cup W$, and identify matching vertices of $W$ (Figure~\ref{fig:gadgets}, right).
Because each copy has no edges between its terminals, the resulting graph is simple, has no edges within $W$, and has $W$ separating $x$ from $y$.

Let $(A_1,A_2)$ be drawn from the product of the two free laws on the separate copies, with component counts $c_1,c_2$.
Let $b_1,b_2$ be the numbers of components meeting $W$ in the two copies, and let $b$ be the number of components meeting $W$ after gluing along $W$ (i.e., after taking the join of the two partitions induced on $W$).
Components not meeting $W$ are unaffected by gluing, whereas the $b_1+b_2$ components meeting $W$ merge into $b$ components, so the glued component count is $c_1+c_2-b_1-b_2+b$.
Hence the glued random-cluster law is obtained from the independent product law by tilting by $q^{k-b_1-b_2+b}$ and normalizing (multiplying by the constant $q^k$ for convenience).
Both the tilt and all terminal connection events depend solely on the pair of terminal partitions, which range over a finite set, so we may pass to the limit $m\to\infty$ directly.

Call a one-block terminal state \emph{active} and an all-singleton state \emph{inactive}.
In the four limiting states of the two copies:
\begin{itemize}
\item both inactive: $b_1=b_2=b=k$, so $k-b_1-b_2+b=0$ and tilt $=1$;
\item one active, one inactive: $\{b_1,b_2\}=\{1,k\}$ and $b=1$, so $k-b_1-b_2+b=0$ and tilt $=1$;
\item both active: $b_1=b_2=b=1$, so $k-b_1-b_2+b=k-1$ and tilt $=Q:=q^{k-1}$.
\end{itemize}
Writing $D=(1-p)^2+2p(1-p)+Qp^2=1+(Q-1)p^2$, the limiting correlations are, for every $w\in W$,
\[
 \tau(x,y)=\frac{Qp^2}{D},\qquad
 \tau(x,w)=\tau(w,y)=\frac{p(1-p)+Qp^2}{D}=\frac{p+(Q-1)p^2}{D}.
\]
The limiting ratio in~\eqref{eq:simon} is therefore
\begin{equation}\label{eq:ratio}
 \frac{\tau(x,y)}{\sum_{w\in W}\tau(x,w)\tau(w,y)}
 =\frac{Q}{k}\,\frac{1+(Q-1)p^2}{(1+(Q-1)p)^2}
 \;\longrightarrow\;\frac{Q}{k}=\frac{q^{k-1}}{k}\qquad(p\downarrow 0).
\end{equation}
For each fixed $p\in(0,1)$ the limiting denominator is strictly positive.
Thus for any $\varepsilon>0$, choosing $p$ small enough and then taking $m$ large enough produces a finite simple graph (with no edges within $W$) whose correlation ratio exceeds $q^{k-1}/k-\varepsilon$.
\end{proof}

\section{A self-contained complete-graph construction}\label{sec:clique}

Fix real $q>2$.
Let $Z_n(r,u)$ denote the free random-cluster partition function of the complete graph $K_n$ at cluster weight $r\ge 1$ and uniform edge weight $u\ge 0$.
Following the component-coloring method of Bollob\'as, Grimmett, and Janson~\cite{BGJ}, we prove only the component-size gap needed for Lemma~\ref{lem:gadget}, avoiding any invocation of the full mean-field phase-transition theorem.

\begin{lemma}[Component-size gap on $K_n$]\label{lem:gap}
For every real $q>2$, there exist constants $0<\lambda_*<q$, $\delta>0$, and $c>0$ such that for all sufficiently large $n$, under the free random-cluster measure on $K_n$ with uniform edge weight $u=\lambda/n$:
\begin{enumerate}
\item At $\lambda=\lambda_*$, the probability that no component has size at least $\delta n$ is at most $e^{-cn}$.
\item Uniformly over all $\lambda\in[0,\lambda_*]$, the probability that there exists a component with size in $[n^{1/3},\delta n)$ is at most $e^{-cn^{1/3}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first obtain an exponential lower bound on $Z_n(q,\lambda_*/n)$ over the forest bound $B_n(q,\lambda_*/n)$ via random component coloring, deduce assertion~(1) by grouping small-component configurations by spanning forests, and deduce assertion~(2) by reducing intermediate components to a subcritical Erd\H{o}s--R\'enyi exploration on the red vertices.

Because every edge added to an empty $n$-vertex graph reduces the number of components by at most~$1$, we have $c(A)\ge n-|A|$ for every $A\subseteq E(K_n)$.
For any $r\ge 1$ and $u\ge 0$ this yields the binomial lower bound
\[
 Z_n(r,u)
 =\sum_{A\subseteq E(K_n)}r^{c(A)}u^{|A|}
 \ge \sum_{A\subseteq E(K_n)}r^{n-|A|}u^{|A|}
 =r^n\Bigl(1+\frac{u}{r}\Bigr)^{\binom{n}{2}}
 =:B_n(r,u).
\]
Next, expand $q^{c(A)}=(1+(q-1))^{c(A)}$ by independently coloring each open component red with probability $1/q$ and leaving it uncolored otherwise.
Let $R\subseteq [n]$ be the union of the red components.
No open edge crosses between $R$ and $[n]\setminus R$, the internal red edges carry component weight~$1$ and contribute $(1+u)^{\binom{|R|}{2}}$, and the uncolored vertices carry component weight $q-1$.
Decomposing by $m=|R|$ yields the exact identity
\begin{equation}\label{eq:coloring}
 Z_n(q,u)=\sum_{m=0}^n\binom{n}{m}(1+u)^{\binom{m}{2}}Z_{n-m}(q-1,u).
\end{equation}
Retain only the single term $m=\lfloor an\rfloor$ for a fixed $a\in(0,1)$, and bound $Z_{n-m}(q-1,u)\ge B_{n-m}(q-1,u)$ (valid since $q-1>1$).
With $u=\lambda/n$, Stirling's estimate $\log(n!)=n\log n-n+O(\log n)$ and $\log(1+s/n)=s/n+O(n^{-2})$ yield
\[
 \liminf_{n\to\infty}\frac{1}{n}\log\frac{Z_n(q,\lambda/n)}{B_n(q,\lambda/n)}
 \ge f_\lambda(a),
\]
where, using the identity $a^2+(1-a)^2/(q-1)-1/q=\frac{q}{q-1}(a-1/q)^2$,
\[
 f_\lambda(a)=-a\log(qa)-(1-a)\log\frac{q(1-a)}{q-1}+\frac{\lambda q}{2(q-1)}(a-1/q)^2.
\]
Direct differentiation gives $f_q(1/q)=f'_q(1/q)=f''_q(1/q)=0$, whereas
\[
 f'''_q(1/q)=\frac{1}{(1/q)^2}-\frac{1}{(1-1/q)^2}=q^2\left(1-\frac{1}{(q-1)^2}\right)>0
\]
because $q>2$.
Hence we may fix $a\in(1/q,1)$ with $f_q(a)>0$, and then choose $\lambda_*\in(0,q)$ close enough to $q$ so that $f_{\lambda_*}(a)>0$.
Consequently, there exists $d>0$ such that for all sufficiently large $n$,
\begin{equation}\label{eq:Z-boost}
 Z_n(q,\lambda_*/n)\ge e^{dn}B_n(q,\lambda_*/n).
\end{equation}

For assertion~(1), consider configurations $A$ in which every component has size strictly less than $\delta n$.
Assign to each such $A$ a spanning forest $F\subseteq A$ of its connected components, so $c(A)=c(F)=n-|F|$.
If the component sizes of $F$ are $s_1,\dots,s_r<\delta n$, every extra edge in $A\setminus F$ joins two vertices in the same component of $F$, so the number of available extra edges is at most $\sum_i\binom{s_i}{2}\le\frac{\delta n}{2}\sum_i s_i=\delta n^2/2$.
Summing $u^{|A\setminus F|}$ over all subsets of these available extra edges contributes at most $(1+u)^{\delta n^2/2}$ per forest $F$.
Summing $q^{n-|F|}u^{|F|}$ over all forests $F$ is at most the sum over all edge subsets $F\subseteq E(K_n)$, which equals $B_n(q,u)$.
At $u=\lambda_*/n$, we have $(1+\lambda_*/n)^{\delta n^2/2}\le e^{\lambda_*\delta n/2}$.
Choosing $\delta>0$ with $\lambda_*\delta/2<d/2$ and dividing by~\eqref{eq:Z-boost} gives probability at most $e^{-(d/2)n}$, proving~(1).

For assertion~(2), since $\lambda_*<q$ and $q>2$, choose $b$ satisfying $1/q<b<\min\{1,1/\lambda_*\}$, and shrink $\delta>0$ if necessary so that $1/q+\delta<b$.
Suppose $A$ lies in the event $\mathcal{E}_{\mathrm{mid}}$ that some component has size in $[n^{1/3},\delta n)$, and pick one such component $C^*(A)$ deterministically before coloring.
Independently color each component of $A$ red with probability $1/q$.
Given $A\in\mathcal{E}_{\mathrm{mid}}$, the component $C^*$ is red with probability $1/q$; conditioned on $A$ and on $C^*$ being red, the expected size of the red vertex set $R$ is $|C^*|+\frac{1}{q}(n-|C^*|)<(1/q+\delta)n$.
By Markov's inequality,
\[
 \Prob\bigl(C^*\text{ is red and }|R|\le bn\,\big|\,A\bigr)
 \ge \frac{1}{q}\left(1-\frac{1/q+\delta}{b}\right)=:p_0>0.
\]
Whenever $C^*$ is red, it remains a connected component of the red subgraph $A|_R$ because no open edge connects $R$ to $[n]\setminus R$.
Therefore
\[
 p_0\,\fk_{K_n}(\mathcal{E}_{\mathrm{mid}})
 \le \Prob\bigl(|R|\le bn\text{ and }A|_R\text{ has a component of size }\ge n^{1/3}\bigr).
\]

By the coloring decomposition~\eqref{eq:coloring}, conditional on the red vertex set $R$ of size $m=|R|\le bn$, the edges of $A|_R$ are independent Bernoulli random variables with open probability $u/(1+u)\le \lambda/n\le\lambda_*/n$.
Fix a starting vertex $v\in R$ and run a breadth-first exploration of its red component.
At each step, testing edges from the active vertex to undiscovered vertices of $R$ discovers a number of new vertices stochastically dominated by an independent $\mathrm{Bin}(m,\lambda_*/n)$ variable (by padding with independent trials up to $m$ and raising the edge probability to $\lambda_*/n$).
Setting $s=\lceil n^{1/3}\rceil$, reaching component size at least $s$ requires at least $s-1$ discoveries during the first $s-1$ steps.
For any $h>0$, the exponential Markov inequality bounds this probability by
\[
 e^{-h(s-1)}\Bigl(1+\frac{\lambda_*}{n}(e^h-1)\Bigr)^{m(s-1)}
 \le \exp\Bigl((s-1)\bigl[b\lambda_*(e^h-1)-h\bigr]\Bigr).
\]
Because $b\lambda_*<1$, the derivative of $b\lambda_*(e^h-1)-h$ at $h=0$ is $b\lambda_*-1<0$, so the bracket is strictly negative for a fixed small $h>0$.
Taking a union bound over all $m\le n$ starting vertices $v\in R$ and dividing by $p_0$ yields assertion~(2) uniformly over $\lambda\in[0,\lambda_*]$ after reducing $c>0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:gadget}]
We attach $t$ terminals to $K_n$ with weak edges $s_n=n^{-3/4}$ so that the clique marginal preserves the component-size gap of Lemma~\ref{lem:gap}, large components absorb all terminals, small components leave them disconnected, and continuity in $\lambda$ tunes the one-block probability to $p$.

Start with the complete graph $K_n$ of edge weight $u=\lambda/n$ from Lemma~\ref{lem:gap} and adjoin $t$ marked terminals, joining each terminal to every vertex of $K_n$ by an edge of weight $s_n=n^{-3/4}$, with no edges between the terminals.
Let $G_n(\lambda)$ be this simple graph.

Fix any clique configuration $A_K\subseteq E(K_n)$.
Adding the $t$ isolated terminals multiplies the weight by $q^t$.
For any subset $A_T$ of the $tn$ terminal edges, adding $A_T$ cannot increase the component count, so $c(A_K\cup A_T)\le c(A_K)+t$.
Summing over all $A_T$ therefore multiplies the weight of $A_K$ by a factor lying in $\bigl[q^t,\,q^t(1+s_n)^{tn}\bigr]$.
Since $(1+s_n)^{tn}\le\exp(tn^{1/4})$, the probability of any clique event under the clique marginal of $\fk_{G_n(\lambda)}$ is at most $\exp(tn^{1/4})$ times its probability under $\fk_{K_n}$.
Because $1/4<1/3<1$, both exceptional probabilities in Lemma~\ref{lem:gap} still tend to $0$ under $\fk_{G_n(\lambda)}$ (at $\lambda=\lambda_*$ for~(1), and uniformly over $\lambda\in[0,\lambda_*]$ for~(2)).

Now condition on $A_K$.
Even given arbitrary partial information about the other terminal edges, each terminal edge opens with conditional probability in $[s_n/(q+s_n),\,s_n/(1+s_n)]$.
\begin{itemize}
\item If $A_K$ has a component $C$ of size at least $\delta n$, the probability that a given terminal has no open edge to $C$ is at most $(1-s_n/(q+s_n))^{|C|}\le\exp(-\delta n s_n/(q+s_n))$.
By a union bound over all $t$ terminals, all $t$ terminals connect to $C$ (producing the one-block terminal partition) except with probability at most $t\exp(-\delta n^{1/4}/(q+1))=o(1)$.
\item If every component $C_i$ of $A_K$ has size $a_i<n^{1/3}$, then any path between two distinct terminals must enter some clique component $C_i$ from one terminal $u$ and exit $C_i$ to a distinct terminal $u'$, requiring two distinct open terminal edges $e_1\in\{u\}\times C_i$ and $e_2\in\{u'\}\times C_i$.
Using the upper bound $s_n/(1+s_n)\le s_n$ on each edge sequentially, each such pair is open with probability at most $s_n^2$.
Summing over $\binom{t}{2}$ terminal pairs and all pairs of vertices within each $C_i$ bounds the probability of any non-singleton terminal partition by
\[
 \binom{t}{2}s_n^2\sum_i a_i^2
 \le \binom{t}{2}n^{-3/2}\cdot n^{1/3}\sum_i a_i
 =\binom{t}{2}n^{-1/6}=o(1).
\]
\end{itemize}
Combining these bounds with Lemma~\ref{lem:gap} shows that the total probability of all intermediate terminal partitions (neither one-block nor all-singleton) tends to $0$ uniformly in $\lambda\in[0,\lambda_*]$.
At $\lambda=0$, $A_K$ is empty ($a_i=1$) so the one-block probability is $o(1)$; at $\lambda=\lambda_*$, it is $1-o(1)$.
For each sufficiently large $n$, the one-block probability is a rational function of $\lambda$ with strictly positive denominator, hence continuous on $[0,\lambda_*]$.
By the intermediate value theorem, there exists $\lambda_n\in(0,\lambda_*)$ where the one-block probability equals $p$, and uniform vanishing of intermediate partitions completes the proof.
\end{proof}

\section{Uniform edge weights, large girth, and maximum degree three}\label{sec:sparse}

We now prove the graph-class refinements~(1) and~(2) in Theorem~\ref{thm:main}.

Consider a finite two-terminal network $N$ with distinguished terminals $a\ne b$.
Let $A_0$ and $A_1$ denote the sums of $q^{c_{\mathrm{int}}(A)}\prod_{e\in A}v_e$ over edge configurations $A\subseteq E(N)$ in which $a$ and $b$ are disconnected or connected in $N$, respectively, where $c_{\mathrm{int}}(A)$ counts only components of $(V(N),A)$ containing neither $a$ nor $b$.
When $N$ is attached to any surrounding graph $G_{\mathrm{out}}$ solely at $a$ and $b$, each outside configuration $A_{\mathrm{out}}$ has the same component count on $V(G_{\mathrm{out}})$ whether $N$ is in a disconnected state or $ab$ is absent, and likewise whether $N$ is in a connected state or $ab$ is present.
Summing over $A\subseteq E(N)$ therefore replaces $N$ by a single edge $ab$ of effective weight $A_1/A_0$ (up to the common factor $A_0$), preserving the exact joint connection law on $V(G_{\mathrm{out}})$.

Enumerating the four states of two edges with weights $u,v>0$ shows that parallel composition gives effective weight $u+v+uv$ (so $1+v_{\mathrm{eff}}$ multiplies in parallel) and series composition gives effective weight $uv/(q+u+v)$.
Writing the transmissivity parameter $r(v)=v/(q+v)\in(0,1)$, series composition satisfies $r(uv/(q+u+v))=r(u)r(v)$, with inverse $v=q\,r/(1-r)$.

\begin{proof}[Proof of constraints~(1) and~(2) in Theorem~\ref{thm:main}]
Starting from a finite weighted sharpness graph $G_0$ from Section~\ref{sec:sharpness}, constraint~(1) approximates every edge weight by parallel bundles of long even-length paths of fixed weight $v$, while constraint~(2) splits each vertex into a degree-at-most-three port path and subdivides all edges using a single transmissivity $r_N=e^{-1/N}$ so internal port paths contract with probability tending to~$1$.

Fix $\varepsilon>0$ and let $G_0$ be a finite simple weighted graph from Section~\ref{sec:sharpness} with no edges within $W$, whose correlation ratio in~\eqref{eq:simon} exceeds $q^{k-1}/k-\varepsilon/2$, discarding any zero-weight edges.

For constraint~(1), fix any prescribed uniform edge weight $v>0$ and an even integer $m\ge g/2$.
A path of length $m$ with weight $v$ on every edge has effective transmissivity $r(v)^m$ and effective weight $u_m=q\,r(v)^m/(1-r(v)^m)\to 0$ as $m\to\infty$.
For each edge of $G_0$ with target weight $z>0$, replace it by $\lfloor\log(1+z)/\log(1+u_m)\rfloor$ internally disjoint paths of length $m$ in parallel.
Their combined effective weight is $(1+u_m)^{\lfloor\log(1+z)/\log(1+u_m)\rfloor}-1\to z$ as $m\to\infty$.
The resulting graph is simple (since $m\ge 2$), bipartite (place all vertices of $G_0$ on one side of the bipartition and alternate along each even-length path), and has girth at least $2m\ge g$ (every cycle traverses at least two whole length-$m$ paths).
Moreover $W$ still separates $x$ from $y$.
By continuity of the finite rational correlation functions in the edge weights, choosing $m$ large enough makes the correlation ratio exceed $q^{k-1}/k-\varepsilon$.

For constraint~(2), split each vertex $a\in V(G_0)$ of degree $d_a$ into a path of $d_a+1$ vertices consisting of $d_a$ distinct port vertices (one for each edge of $G_0$ incident to $a$) together with a distinguished representative $a^*$.
Because $G_0$ has no edges within $W$, for each $w\in W$ we may arrange all ports incident to the $x$-side of $G_0$ before $w^*$ along $w$'s path and all ports incident to the $y$-side after $w^*$.
Every vertex in this expanded graph $G_1$ has degree at most~$3$ (each port has at most two internal path neighbors and one original edge; each representative $a^*$ has degree at most~$2$), $G_1$ is simple, and the $k$-vertex set $W^*=\{w^*:w\in W\}$ separates $x^*$ from $y^*$.

Fix an even integer $m\ge g/3$.
For large $N$, give every edge of a subdivided graph $G_1^{(N)}$ the common transmissivity $r_N=e^{-1/N}$ (uniform edge weight $v_N=qr_N/(1-r_N)$) as follows:
replace every internal port-path edge of $G_1$ by a path of even length $m$, and replace every original edge of $G_0$ with target weight $z>0$ by a path of even length $\ell_N\ge m$ chosen so that $\ell_N/N\to-\log r(z)$ as $N\to\infty$.
Then $G_1^{(N)}$ is simple, bipartite (all vertices of $G_1$ lie in one color class), has maximum degree at most~$3$, and has girth at least $3m\ge g$ (since $G_1$ is simple, every cycle in $G_1$ has at least $3$ edges, each subdivided to length $\ge m$).

Reduce each subdivided path to its single effective edge on $G_1$.
Each original edge of $G_0$ receives effective weight converging to its target $z$, while each internal port-path edge receives effective transmissivity $r_N^m=e^{-m/N}\to 1$, hence effective weight $u_N^{\mathrm{int}}=q\,e^{-m/N}/(1-e^{-m/N})\to\infty$.
By the conditional lower bound of Section~\ref{sec:upper}, each internal port edge is closed with probability at most $q/(q+u_N^{\mathrm{int}})\to 0$.
Since the number of internal port edges is fixed independently of $N$, a union bound shows that all internal port edges are simultaneously open with probability tending to~$1$ as $N\to\infty$.
Conditioned on all internal port edges being open, contracting each vertex's port path back to a single vertex preserves component counts and induces the free random-cluster law on $G_0$ with edge weights converging to their targets.
Hence all correlations among $\{x^*,y^*\}\cup W^*$ converge to those of $G_0$, completing the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Sharp constant with one correlation restricted}\label{sec:restricted}

Let $V=L\sqcup W\sqcup R$ with $x\in L$, $y\in R$, and no $L$--$R$ edges.
Split $G$ into two edge-disjoint subgraphs $G_1=(L\cup W,E_1)$ and $G_2=(R\cup W,E_2)$ by assigning every edge incident to $L$ to $E_1$, every edge incident to $R$ to $E_2$, and each $W$--$W$ edge arbitrarily to either $E_1$ or $E_2$ (in particular, $G_1$ is the induced subgraph $G[L\cup W]$ when all $W$--$W$ edges are assigned to $E_1$).
In the spirit of Lieb's refinement~\cite{Lieb}, consider the restricted-side vertex-separator inequality
\begin{equation}\label{eq:restricted}
 \tau_G(x,y)\le C_q^{\mathrm{L}}(k)\sum_{w\in W}\tau_{G_1}(x,w)\tau_G(w,y),
\end{equation}
where we use the superscript $\mathrm{L}$ specifically for this vertex-separator formulation.

\begin{theorem}[Sharp restricted-side constant]\label{thm:left}
For every real $q>2$ and every integer $k\ge 1$, the least universal constant in~\eqref{eq:restricted} is
\[
 C_q^{\mathrm{L}}(k)=\max\left\{\frac{q^{k-1}}{k},\,q^{k-2}\right\}.
\]
This holds for arbitrary assignments of $W$--$W$ edges, when $G_1$ is required to be induced, and even when all edges share a prescribed uniform weight $v>0$.
At $q=2$, the sharp constant is $C_2^{\mathrm{L}}(k)=1$ for every $k\ge 1$.
\end{theorem}

Note that for $2<q<k$ (with $k\ge 3$), the restricted-side constant $q^{k-2}$ strictly exceeds the unrestricted constant $q^{k-1}/k$.

\begin{proof}
For the upper bound we express $\fk_G$ as a tilted product of $\fk_{G_1}$ and $\fk_{G_2}$, condition on the cluster $B$ of $x$ in $G_1$ to factor the gluing tilt into $T_0 F_U$, and split the event $\{j\ge 1\}$ into $j=|U|$ and $1\le j<|U|$; for the lower bound we glue a Lemma~\ref{lem:gadget} copy to a two-block wired second side, and at $q=2$ we restrict the blue current to $G_1$.

Sample $(A_1,A_2)$ from the independent product $\fk_{G_1}\otimes\fk_{G_2}$.
As in Section~\ref{sec:sharpness}, the Radon--Nikodym derivative of $\fk_G$ relative to $\fk_{G_1}\otimes\fk_{G_2}$ is $T/D$, where $T=q^{k-b_1-b_2+b}$ and $D=\E_{G_1\otimes G_2}[T]$; here $b_i$ counts components of $A_i$ meeting $W$ and $b$ counts components of $A_1\cup A_2$ meeting $W$.
Opening an edge in $A_1$ either leaves the $W$-partition of $A_1$ unchanged (so $b_1$ and $b$ are unchanged) or merges two $W$-blocks of $A_1$ (reducing $b_1$ by $1$ and reducing $b$ by $0$ or $1$).
Thus $k-b_1-b_2+b$ is nondecreasing in $A_1$ and symmetrically in $A_2$, so $T$ is increasing on each side.

In the independent first side $A_1\sim\fk_{G_1}$, let $B$ be the open cluster of $x$ and set $U=B\cap W$.
If $U=\varnothing$, then $B\subseteq L$ and $x$ cannot reach $y$ in $A_1\cup A_2$.
Otherwise $1\le |U|\le k$.
Let $G'_1$ be obtained from $G_1$ by deleting all edges incident to $B$ (keeping the vertices of $B$ as isolated vertices), and set $H=G'_1\cup G_2$.
Conditioned on $B$, the remaining edges $A'_1=A_1\cap E(G'_1)$ follow the free law $\fk_{G'_1}$ independently of $A_2\sim\fk_{G_2}$.
Let $T_0$ be the same gluing tilt for $(A'_1,A_2)$ and $D_0=\E_{G'_1\otimes G_2}[T_0]$.
Because $T$ is increasing in the first-side edges, deletion monotonicity on side~$1$ gives $D_0\le D$.

Compare $T(A_1,A_2)$ with $T_0(A'_1,A_2)$.
In $A'_1$, the $|U|$ vertices of $U$ are isolated; restoring the connected cluster $B$ merges them into one block of $A_1$, decreasing $b_1$ by $|U|-1$.
In $A'_1\cup A_2$, because no edge of $G'_1$ touches $B$ and no edge of $G_2$ touches $L$, restoring $B$ merges exactly the $b_U(H)$ components of $H$ meeting $U$ into one, decreasing $b$ by $b_U(H)-1$.
Hence $(k-b_1-b_2+b)-(k-b'_1-b_2+b_0)=(|U|-1)-(b_U(H)-1)=|U|-b_U(H)$, giving $T=T_0 F_U$ where $F_U=q^{|U|-b_U(H)}$.
Moreover, $x\conn y$ in $A_1\cup A_2$ iff the cluster $D_y$ of $y$ in $H$ meets $U$; set $j=|D_y\cap U|$.
Because $T_0/D_0$ is the density of $\fk_H$ relative to $\fk_{G'_1}\otimes\fk_{G_2}$, we obtain
\[
 \E_{G_1\otimes G_2}\!\left[\frac{T}{D}\,\ind_{x\conn y}\,\Big|\,B\right]
 =\frac{D_0}{D}\,\E_H\bigl[F_U\,\ind_{j\ge 1}\bigr].
\]
On the event $\{j\ge 1\}$:
\begin{itemize}
\item If $j=|U|$, then $U\subseteq D_y$, so $b_U(H)=1$ and $F_U/j=q^{|U|-1}/|U|\le q^{k-1}/k$ (for $q>2$).
\item If $1\le j<|U|$, then $U\setminus D_y\ne\varnothing$, so $b_U(H)\ge 2$ and $F_U/j\le q^{|U|-2}\le q^{k-2}$.
\end{itemize}
Combining both cases gives $F_U\ind_{j\ge 1}\le\max\{q^{k-1}/k,q^{k-2}\}\,j$ pointwise.
Using $D_0/D\le 1$ and $\E_H[j]=\sum_{w\in U}\tau_H(w,y)\le\sum_{w\in U}\tau_G(w,y)$ yields
\[
 \E_{G_1\otimes G_2}\!\left[\frac{T}{D}\,\ind_{x\conn y}\,\Big|\,B\right]
 \le \max\left\{\frac{q^{k-1}}{k},\,q^{k-2}\right\}\sum_{w\in U}\tau_G(w,y).
\]
Averaging over $B\sim\fk_{G_1}$ and noting $\fk_{G_1}(w\in U)=\tau_{G_1}(x,w)$ proves the upper bound in~\eqref{eq:restricted}.

For the lower bound, since $\tau_{G_1}(x,w)\le\tau_G(x,w)$ by deletion monotonicity, Theorem~\ref{thm:main} already gives $C_q^{\mathrm{L}}(k)\ge q^{k-1}/k$.
For $k\ge 2$, take $G_1$ from Lemma~\ref{lem:gadget} with terminals $\{x\}\cup W$ (and no $W$--$W$ edges).
On the second side $G_2$, join $y$ to one vertex $w_0\in W$ and add a new vertex joined to every $w\in W\setminus\{w_0\}$, sending all edge weights of $G_2$ to $+\infty$ so every edge of $G_2$ opens with probability tending to~$1$.
Then $G$ has no $W$--$W$ edges (so $G_1$ is induced), and in the limit $G_2$ induces the two-block partition $\{w_0\}\sqcup(W\setminus\{w_0\})$ on $W$ ($b_2=2$).
For the inactive left state ($b_1=k,b=2$), the gluing tilt is $q^{k-k-2+2}=1$; for the active left state ($b_1=1,b=1$), it is $Q':=q^{k-1-2+1}=q^{k-2}$.
Thus the full probability of an active left state converges to $a=Q'p/(1-p+Q'p)$, with $\tau_G(x,y)=a$, $\tau_{G_1}(x,w)=p$ for all $w\in W$, $\tau_G(w_0,y)=1$, and $\tau_G(w,y)=a$ for all $w\in W\setminus\{w_0\}$.
The limiting ratio in~\eqref{eq:restricted} is
\[
 \frac{a}{p\bigl(1+(k-1)a\bigr)}
 =\frac{Q'}{(1-p+Q'p)(1+(k-1)a)}
 \;\longrightarrow\;Q'=q^{k-2}\qquad(p\downarrow 0).
\]
Applying the series--parallel replacement of Section~\ref{sec:sparse} separately within $G_1$ and $G_2$ preserves the side split and achieves both lower bounds at any prescribed uniform weight $v>0$.

Finally, for $q=2$, repeat the random-current injection of Section~\ref{sec:upper} with red current $n_1\in\mathbb{Z}_{\ge 0}^{E(G)}$ ($\partial n_1=\{x,y\}$) and blue current $n_2\in\mathbb{Z}_{\ge 0}^{E_1}$ ($\partial n_2=\varnothing$), extended by zero to $E(G)$ so every copy of an edge outside $E_1$ is red.
On the deterministic simple $x$--$y$ path $\gamma(m)$ in $\mathrm{supp}(m)$, let $w=w(m)$ be its first vertex in $W$, and toggle copy~$1$ of each edge along the $x$--$w$ prefix.
Every edge of this prefix has an endpoint in $L$ and therefore lies in $E_1$, so blue remains supported on $E_1$ while the source sets become $\partial n'_1=\{w,y\}$ and $\partial n'_2=\{x,w\}$.
Summing over $m$ gives $T^G_{\{x,y\}}T^{G_1}_\varnothing\le\sum_{w\in W}T^{G_1}_{\{x,w\}}T^G_{\{w,y\}}$, hence $C_2^{\mathrm{L}}(k)\le 1$.
A length-two path gives equality.
\end{proof}

\section{The interval from percolation to Ising (\texorpdfstring{$1\le q\le 2$}{1 <= q <= 2})}\label{sec:interval}

Grimmett's Open Problem~3~\cite[\S1.9]{Gr} asks for a version of Simon's inequality for the random-cluster model with $q\in[1,2]$, where the endpoints $q=1$ and $q=2$ satisfy~\eqref{eq:simon} with coefficient~$1$ and the interior $1<q<2$ remains open in general.
Theorem~\ref{thm:main} already settles this whenever $q^{k-1}\le k$.
We now prove a one-step deletion inequality for all $1\le q\le 2$ that yields coefficient~$1$ for arbitrarily large separators when one side is a tree of two-terminal networks, and then establish exact finite-radius extremality of wired trees under a degree bound.
The general separator case for $1<q<2$ remains open.

\begin{theorem}[Deletion-credit and tree-side inequality]\label{thm:recur}
Suppose $1\le q\le 2$ and $x\ne y$ in a finite multigraph $G$.
Discard loops at $x$; for each non-loop edge $e$ incident to $x$, let $i(e)$ be its other endpoint and $t_e=v_e/(q+v_e)$.
Then
\begin{equation}\label{eq:recur}
 \tau_G(x,y)\le\sum_{e\ni x}
 \frac{t_e\,\tau_{G-e}(i(e),y)}{1+(q-1)t_e\,\tau_{G-e}(x,i(e))}.
\end{equation}
In particular, the restricted-side inequality~\eqref{eq:restricted} holds with coefficient~$1$ whenever $G_1$ is a tree rooted at $x$ with $W$ among its leaves (or is obtained from such a tree by replacing each edge with an arbitrary finite two-terminal network attached only at its endpoints), with $G_2$ unrestricted.
\end{theorem}

\begin{proof}
Loops neither alter component counts nor create new connections, so discarding them does not change $\fk_G$; parallel edges remain allowed.
Call an edge $e$ incident to $x$ a \emph{hit} in configuration $A$ if $e\in A$ and $i(e)$ connects to $y$ in $A$ via a path avoiding $x$ (allowing a length-zero path when $i(e)=y$).
Let $J$ be the number of hits.
Then $\{x\conn y\}=\{J>0\}$, since the first edge of any simple $x$--$y$ path is a hit.
Assign each hit edge credit~$1$ when $J=1$ and credit $1/q$ when $J\ge 2$, and let $r_e$ be the expected credit of edge $e$.
Because $1\le q\le 2$, we have $2/q\ge 1$, so the total credit is at least $\ind_{x\conn y}$ and hence $\tau_G(x,y)\le\sum_{e\ni x}r_e$.

Fix $e\ni x$.
A configuration $A$ has $e$ as a hit iff $e\in A$ and $A'=A\setminus\{e\}$ connects $i(e)$ to $y$ avoiding $x$.
In $A'$, restoring $e$ merges two components iff $x\not\conn i(e)$ in $A'$.
Since $i(e)\conn y$ in $A'$, we have $x\conn i(e)$ in $A'$ iff $x\conn y$ in $A'$, iff $A'$ contains another hit edge (i.e., $J(A)\ge 2$).
Thus:
\begin{itemize}
\item if $J(A)=1$, restoring $e$ multiplies the weight by $v_e/q$ and $e$ gets credit~$1$;
\item if $J(A)\ge 2$, restoring $e$ multiplies the weight by $v_e$ and $e$ gets credit~$1/q$.
\end{itemize}
In both cases the weight multiplier times the credit equals $v_e/q$.
Summing over $A'\subseteq E\setminus\{e\}$ yields
\[
 r_e=\frac{v_e\Z_{G-e}}{q\Z_G}\,\fk_{G-e}\bigl(i(e)\conn y\text{ avoiding }x\bigr).
\]
Summing over the two states of $e$ gives
\begin{equation}\label{eq:Z-ratio}
 \frac{\Z_G}{\Z_{G-e}}
 =1+\frac{v_e}{q}\bigl(1+(q-1)\tau_{G-e}(x,i(e))\bigr).
\end{equation}
Since $(v_e/q)/\bigl(1+\frac{v_e}{q}(1+(q-1)\tau_{G-e}(x,i(e)))\bigr)=t_e/(1+(q-1)t_e\tau_{G-e}(x,i(e)))$, dropping the avoidance constraint yields~\eqref{eq:recur}.

For the tree-side consequence, first replace each two-terminal network in $G_1$ by its effective edge as in Section~\ref{sec:sparse}, preserving $\tau_G$ and $\tau_{G_1}$.
Iterate~\eqref{eq:recur} (dropping the denominators $\ge 1$) starting at $x$ and stopping whenever a vertex of $W$ is reached.
Each traversed edge of the tree $G_1$ is deleted upon traversal; since $G_1$ is a tree rooted at $x$ with $W$ among its leaves and $G_2$ touches $G_1$ only at $W$, every non-$W$ vertex reached has only its downward tree edges remaining, so each branch descends a simple path from $x$ until terminating at a leaf (giving $0$ if not in $W$, or $\tau_{G'}(w,y)\le\tau_G(w,y)$ if $w\in W$).
For each $w\in W$, the coefficient multiplying $\tau_G(w,y)$ is the product of $t_e$ along the unique $x$--$w$ path in $G_1$, which equals $\tau_{G_1}(x,w)$ because edge states on a tree are independent with opening probabilities $t_e$.
\end{proof}

\subsection{Exact finite-radius extremality of wired trees}

The next lemma gives a nonlinear counterpart of~\eqref{eq:recur} for $1\le q\le 2$, generalizing cavity bounds in the Ising setting (compare Pei~\cite[Lemma~2.1]{Pei} for Ising models in magnetic fields).
For $a,b\in[0,1]$, define the parallel-transmissivity operation
\[
 a\oplus b=\frac{a+b+(q-2)ab}{1+(q-1)ab}.
\]
With $L(a)=(1+(q-1)a)/(1-a)$ on $[0,1)$, direct algebra confirms $L(a\oplus b)=L(a)L(b)$ and $L(t_e)=1+v_e$.
Thus $\oplus$ is commutative, associative, continuous on $[0,1]^2$ (with $a\oplus 1=1$), strictly increasing in each argument on $[0,1)$, and has identity~$0$.

\begin{lemma}[Nonlinear edge-deletion bound]\label{lem:parallel}
For $1\le q\le 2$ and distinct vertices $x,y$ in a finite multigraph $G$, after discarding any loops at $x$ (which leaves the marginal of $\fk_G$ on the remaining edges unchanged),
\begin{equation}\label{eq:parallel}
 \tau_G(x,y)\le\bigoplus_{\substack{e\ni x\\ i(e)\ne x}}\bigl(t_e\,\tau_{G-e}(i(e),y)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We first note positive association (FKG) for $\fk_G$ directly from the cyclic Glauber coupling of Section~\ref{sec:upper}.
Starting from the empty configuration, after any finite number of updates each edge indicator is an increasing function of the independent variables $1-U_s$ (where $U_s$ are the update uniforms).
Increasing functions $f,g$ of independent random variables have nonnegative covariance: for one variable $2\,\mathrm{Cov}(f,g)=\E[(f(U)-f(U'))(g(U)-g(U'))]\ge 0$, and for $m$ variables conditioning on the last variable reduces to $m-1$ variables plus the one-variable case on conditional expectations.
Passing to the stationary limit yields positive association for $\fk_G$.

Fix a non-loop edge $e=xi$ incident to $x$, and under $\fk_{G-e}$ set
\[
 A=\tau_{G-e}(x,y),\quad B=\tau_{G-e}(i,y),\quad C=\tau_{G-e}(x,i),\quad D=\fk_{G-e}(x\conn y,\;i\conn y).
\]
When $e$ is added back to $G-e$, the additional weight of $\{x\conn y\}$ (in units of $\Z_{G-e}$) comes from configurations where $e$ is open and at least one of $x,i$ reaches $y$ in $G-e$: if both reach $y$ (probability $D$), $x$ and $i$ are already connected and the multiplier is $v_e$; if exactly one reaches $y$ (probability $A+B-2D$), $x$ and $i$ are disconnected and the multiplier is $v_e/q$.
Dividing $A+(v_e/q)(A+B-2D)+v_e D$ by~\eqref{eq:Z-ratio} and multiplying numerator and denominator by $q/(q+v_e)$ yields
\[
 \tau_G(x,y)=\frac{A+t_e B+(q-2)t_e D}{1+(q-1)t_e C}.
\]
Because $\{x\conn y,i\conn y\}\subseteq\{x\conn i\}$, we have $D\le C$, and by positive association $D\ge AB$.
Since $q-2\le 0\le q-1$, replacing $D$ by $AB$ in the numerator and $C$ by $AB$ in the denominator can only increase the fraction, giving $\tau_G(x,y)\le A\oplus(t_e B)$.
Removing the edges incident to $x$ one by one, applying this inequality to the remaining graph at each step, and bounding each neighbor probability above by $\tau_{G-e}(i(e),y)$ via deletion monotonicity reduces $x$ to an isolated vertex ($A=0$) and proves~\eqref{eq:parallel}.
\end{proof}

\begin{theorem}[Exact finite-radius extremality of wired trees]\label{thm:decay}
Fix $1\le q\le 2$, $0<t<1$, and integers $d\ge 2$, $R\ge 1$.
Over all finite multigraphs $G$ with uniform transmissivity $t$ on every edge, $\deg(u)\le d+1$ for every vertex $u\ne y$, and graph distance $\mathrm{dist}_G(x,y)\ge R$, define
\[
 f_j(m)=\frac{(1+(q-1)tm)^j-(1-tm)^j}{(1+(q-1)tm)^j+(q-1)(1-tm)^j},
 \qquad m_0=1,\quad m_r=f_d(m_{r-1}).
\]
Then the exact maximum of $\tau_G(x,y)$ is $S_R=f_{d+1}(m_{R-1})$.
With the additional constraint $\deg(x)\le d$, the exact maximum is $m_R$.
Both maxima are attained by depth-$R$ trees with all leaves identified to $y$, having $d+1$ (respectively $d$) children at the root $x$ and $d$ children at every other internal vertex.
\end{theorem}

\begin{proof}
Since $L(f_j(m))=L(tm)^j$, the function $f_j(m)$ is the $j$-fold $\oplus$-sum of $tm$, and is increasing in $m$.
We induct on $R\ge 0$, starting from the trivial bound $m_0=1$ at distance $0$.
For $R\ge 1$ and each edge $e$ incident to $x$, deleting $e$ leaves its other endpoint $i(e)$ at distance at least $R-1$ from $y$ in $G-e$.
If $i(e)\ne y$, then $\deg_{G-e}(i(e))\le d$, so the induction hypothesis gives $\tau_{G-e}(i(e),y)\le m_{R-1}$; if $i(e)=y$, then $R=1$ and $\tau_{G-e}(y,y)=1=m_0$.
Because $x$ has at most $d+1$ (respectively $d$) incident edges, Lemma~\ref{lem:parallel} yields $\tau_G(x,y)\le f_{d+1}(m_{R-1})=S_R$ (respectively $f_d(m_{R-1})=m_R$).
In the depth-$R$ wired tree, the subtrees below the root share only $x$ and $y$; by the series rule and induction, each branch has effective transmissivity $t m_{R-1}$ (for $R=1$, each branch is a single edge of transmissivity $t$), so their parallel combination equals $S_R$ (respectively $m_R$).
\end{proof}

\paragraph{Asymptotic decay and critical constants.}
The two critical decay exponents on trees for $1\le q<2$ versus $q=2$ are known from Ayuso Ventura and Berger~\cite[Theorems~2.6--2.7]{AB}; Theorem~\ref{thm:decay} transfers these exact tree values to the extremum over all finite degree-bounded multigraphs at every radius $R$.
Specifically, for fixed $d\ge 2$, $1\le q\le 2$, $0<t<1$, as $R\to\infty$,
\[
 S_R=
 \begin{cases}
  \Theta\bigl((dt)^R\bigr), & 0<t<1/d,\\[2pt]
  \displaystyle\left(\frac{2(d+1)}{(2-q)(d-1)}+o(1)\right)R^{-1}, & t=1/d,\quad 1\le q<2,\\[8pt]
  \displaystyle\left(\sqrt{\frac{3(d+1)}{2(d-1)}}+o(1)\right)R^{-1/2}, & t=1/d,\quad q=2,\\[6pt]
  \Theta(1), & 1/d<t<1.
 \end{cases}
\]
Indeed, $f'_d(0)=dt$ and $a\oplus b<a+b$ for $a,b\in(0,1)$, so for $t\le 1/d$ the sequence $m_r$ decreases strictly to~$0$.
When $t<1/d$, $m_r\le(dt)^r$ and $f_d(m)/(dtm)=1+O(m)$, so $\prod_{r\ge 1} m_r/(dtm_{r-1})$ converges to a positive limit.
When $t>1/d$, $f_d(m)>m$ for small $m>0$, giving a positive lower bound by monotonicity.
At the threshold $t=1/d$, binomial expansion gives $f_d(m)=m-cm^{1+\alpha}+O(m^{2+\alpha})$ with
\[
 (\alpha,c)=
 \begin{cases}
  \bigl(1,\,(2-q)(d-1)/(2d)\bigr), & 1\le q<2,\\
  \bigl(2,\,(d^2-1)/(3d^2)\bigr), & q=2.
 \end{cases}
\]
(For $1\le q<2$, the denominator of $f_d(m)$ has zero linear term; for $q=2$, the numerator is odd and the denominator is even, giving cubic coefficient $\binom{d}{3}/d^3-\binom{d}{2}/d^2=-(d^2-1)/(3d^2)$.)
Hence $m_r^{-\alpha}-m_{r-1}^{-\alpha}\to\alpha c$, so Ces\`aro averaging yields $m_r\sim(\alpha c r)^{-1/\alpha}$, and $S_R/m_{R-1}\to(d+1)t=(d+1)/d$ gives the displayed leading constants.

\section{An explicit \texorpdfstring{$q=3$}{q=3} counterexample and verification}\label{sec:three}

We conclude with an explicit uniform-weight counterexample to coefficient~$1$ in~\eqref{eq:simon} at the first integer beyond Ising, $q=3$, independent of the asymptotic proof in Section~\ref{sec:clique}.

Construct a finite simple graph $G_{2400}$ on $2n+4=4{,}804$ vertices ($n=2400$) as follows: take two disjoint $n$-cliques and four terminal vertices $x,y,w_1,w_2$, join every vertex of the first clique to $\{x,w_1,w_2\}$, and join every vertex of the second clique to $\{y,w_1,w_2\}$, adding no other edges.
Then $W=\{w_1,w_2\}$ ($k=2$) separates $x$ from $y$.
Assign every edge the uniform weight $v=1/872$, and set $b=1+v=873/872$.

\begin{theorem}[Explicit three-state counterexample]\label{thm:three}
For the $4{,}804$-vertex uniform graph $G_{2400}$ at $q=3$ and $v=1/872$ with separator $W=\{w_1,w_2\}$,
\begin{align*}
 1.00320159593247129548
 &<\frac{\tau_{G_{2400}}(x,y)}{\tau_{G_{2400}}(x,w_1)\tau_{G_{2400}}(w_1,y)+\tau_{G_{2400}}(x,w_2)\tau_{G_{2400}}(w_2,y)}\\
 &<1.00320159593247129549.
\end{align*}
\end{theorem}

\begin{proof}
Define the local factor $g_d(i)=b^{\binom{i}{2}+di}/i!$ for integers $d,i\ge 0$.
By the Potts--random-cluster correspondence~\eqref{eq:potts-fk}, sum the Potts spin weight over all $3^n$ colorings of one $n$-clique given fixed colors on its three terminals.
Grouping interior colorings by their color histogram $(i,j,l)$ ($i+j+l=n$) shows that if the three terminals have color multiplicities $(d_1,d_2,d_3)$, the conditional side weight divided by $n!$ is
\[
 \sum_{i+j+l=n} g_{d_1}(i)\,g_{d_2}(j)\,g_{d_3}(l),
\]
because the multinomial coefficient $n!/(i!j!l!)$ counts interior colorings of histogram $(i,j,l)$ and $\binom{i}{2}+d_1 i+\binom{j}{2}+d_2 j+\binom{l}{2}+d_3 l$ counts monochromatic edges on that side.
Up to color and terminal permutations, this evaluates to one of three positive rational numbers: $A$ for $(d_1,d_2,d_3)=(3,0,0)$ (terminal pattern $111$), $B$ for $(2,1,0)$ (pattern $112$), and $C$ for $(1,1,1)$ (pattern $123$).

Put $S=A+2B$, $D=2B+C$, $X=A-B$, and $Y=B-C$.
Conditioned on the separator colors $(\sigma_{w_1},\sigma_{w_2})$, the two sides are independent with identical laws.
When $\sigma_{w_1}=\sigma_{w_2}$, the conditional weights for $\sigma_x$ in the three colors are $(A,B,B)$ (matching color first), summing to $S$; when $\sigma_{w_1}\ne\sigma_{w_2}$, they are $(B,B,C)$ (missing color last), summing to $D$.
Since there are $3$ equal-color assignments and $6$ distinct-color assignments on $W$, the partition function is $3(n!)^2(S^2+2D^2)$ and~\eqref{eq:potts-fk} yields
\[
 \tau_{G_{2400}}(x,y)=\frac{X^2+2Y^2}{S^2+2D^2},\qquad
 \tau_{G_{2400}}(x,w_r)=\tau_{G_{2400}}(w_r,y)=\frac{XS+YD}{S^2+2D^2}\quad(r\in\{1,2\}).
\]
The Simon ratio is therefore
\[
 \frac{(X^2+2Y^2)(S^2+2D^2)}{2(XS+YD)^2}.
\]
Outward-rounded arithmetic encloses a common positive multiple of $(A,B,C)$ in positive intervals $[A_-,A_+]$, $[B_-,B_+]$, $[C_-,C_+]$ satisfying $A_->B_+$ and $B_->C_+$.
Because the operations on positive factors are monotone, rounding down for lower endpoints and up for upper endpoints and subtracting opposite endpoints in differences gives $0<X_-:=A_--B_+\le X\le A_+-B_-=:X_+$ and $0<Y_-:=B_--C_+\le Y\le B_+-C_-=:Y_+$, together with $S_\pm=A_\pm+2B_\pm$ and $D_\pm=2B_\pm+C_\pm$.
To obtain a $20$-digit pure-integer enclosure, set $K=2^{112}$ and $T=320$, start from $P_0=G_0=K$, and iterate $P_{r+1}=\lfloor 873P_r/872\rfloor$ and $G_{i+1}=\lfloor 320G_iP_i/(K(i+1))\rfloor$ (replacing floor by ceiling for upper bounds) to enclose $Kb^r$ and $K\,320^i b^{\binom{i}{2}}/i!$.
Summing over all $481{,}201$ unordered triples $i\ge j\ge l\ge 0$ with $i+j+l=2400$ weighted by orbit multiplicity encloses $6K^4\,320^{2400}(A,B,C)$ (whose common factor cancels by homogeneity), and exact integer cross-multiplication certifies
\begin{align*}
 \frac{100320159593247129548}{10^{20}}
 &<\frac{(X_-^2+2Y_-^2)(S_-^2+2D_-^2)}{2(X_+S_++Y_+D_+)^2}
 \le\frac{(X^2+2Y^2)(S^2+2D^2)}{2(XS+YD)^2}\\
 &\le\frac{(X_+^2+2Y_+^2)(S_+^2+2D_+^2)}{2(X_-S_-+Y_-D_-)^2}
 <\frac{100320159593247129549}{10^{20}},
\end{align*}
as verified by the Python standard-library verifier; the Lean~4 kernel proof independently certifies strict failure and the $8$-digit enclosure $(100320159/10^8,100320160/10^8)$ (Section~\ref{sec:verify}).
\end{proof}

\subsection{Computational and formal verification}\label{sec:verify}

Two independent verification suites are bundled in the accompanying release archive (\nolinkurl{replay.tar.gz}):
\begin{enumerate}
\item \textbf{Python standard-library verifier} (\nolinkurl{replay/check_simon.py}, run via \nolinkurl{replay/replay.sh}): Uses exact integer, exact rational, and directed $28$-digit decimal floating-point arithmetic (no external packages and no transcendental functions).
Because every operation on positive factors is monotone, both rounding directions are evaluated and lower differences subtract upper endpoints.
The script enumerates $C_4$ at $q=9,v=1$ in both random-cluster and spin spaces, verifies the three-terminal histogram and unordered-orbit identities against exhaustive spin enumeration on small cliques ($n=1,\dots,6$), certifies Theorem~\ref{thm:three} both via $28$-digit directed decimal floating-point arithmetic in $(1.00320159,1.00320160)$ and via the pure-integer $K=2^{112}$ orbit enclosure between $1.00320159593247129548$ and $1.00320159593247129549$, and cross-checks wiring tilts, gluing identities, restricted-side bounds, network reductions, coloring identities, deletion credits, wired-tree recursions, and critical Taylor constants across $q\in\{1,3/2,2,5/2,3,9\}$.
\item \textbf{Lean~4 machine-checked finite counterexamples} (\nolinkurl{replay/lean/}, run via \nolinkurl{replay/verify_lean.sh}): Only the two finite counterexamples to coefficient~$1$ (the $C_4$ obstruction in Section~\ref{sec:intro} and the $G_{2400}$ strict failure with $8$-digit enclosure in Theorem~\ref{thm:three}) are formalized in Lean~4; the universal and asymptotic results (Theorems~\ref{thm:main}, \ref{thm:left}, \ref{thm:recur}, and~\ref{thm:decay} and Lemmas~\ref{lem:wire}, \ref{lem:gadget}, \ref{lem:gap}, and~\ref{lem:parallel}) are proved by mathematical arguments in the text.
The release archive ships the pinned Lean toolchain (\nolinkurl{lean/lean-toolchain} for \nolinkurl{leanprover/lean4:v4.32.2}), project manifest (\nolinkurl{lean/lakefile.toml} and \nolinkurl{lean/lake-manifest.json} pinning Mathlib \nolinkurl{v4.32.2}), and all eight modules in \nolinkurl{lean/LeanProject/} listed in Table~\ref{tab:lean}.
Each standalone statement module imports only Mathlib and defines the explicit finite graph, the vertex separator $W$, the free Fortuin--Kasteleyn random-cluster measure, the $q$-state Potts spin model, and a frozen proposition \nolinkurl{Challenge.frozen}.
Each check module imports its statement and proof modules and runs
\begin{quote}\footnotesize
\texttt{example : Challenge.frozen := @Solution.answer}\\
\texttt{\#print axioms Solution.answer}
\end{quote}
with no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms.
Both check modules produce the exact axiom check output:
\begin{quote}\footnotesize
\texttt{Solution.answer : Challenge.frozen}\\
\texttt{'Solution.answer' depends on axioms: [propext, Classical.choice, Quot.sound]}
\end{quote}
\end{enumerate}

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.7cm} >{\raggedright\arraybackslash}p{4.9cm} >{\raggedright\arraybackslash}p{7.5cm} @{}}
\toprule
Counterexample & Bundled Lean~4 files & Machine-checked \texttt{Challenge.frozen} clauses \\
\midrule
$C_4$ ($q=9$, $v=1$, $k=2$) &
\texttt{PottsC4Statement.lean}\newline
\texttt{PottsC4.lean}\newline
\texttt{PottsC4Check.lean} &
\texttt{Separates C4 0 2 W}, \texttt{C4.Reachable 0 2}, $|W|=2$, $\Z_{\mathrm{fk}}=10008\ne 0$, $\tau_{\mathrm{fk}}(0,2)=23/1112$, $\tau_{\mathrm{fk}}(0,w)=\tau_{\mathrm{fk}}(w,2)=113/1112$ ($w\in W$), exact ratio $12788/12769>1$, and FK--Potts equality ($\Z_{\mathrm{potts}}=\Z_{\mathrm{fk}}$, $\tau_{\mathrm{potts}}=\tau_{\mathrm{fk}}$). \\
\addlinespace[4pt]
$G_{2400}$ ($q=3$, $v=1/872$, $k=2$) &
\texttt{PottsThreeColorStatement.lean}\newline
\texttt{PottsThreeColorReduction.lean}\newline
\texttt{PottsThreeColorKernel.lean}\newline
\texttt{PottsThreeColor.lean}\newline
\texttt{PottsThreeColorCheck.lean} &
$|V_{2400}|=4804$, separation and reachability, $|W|=2$, $\Z_{\mathrm{fk}}\ne 0$, FK--Potts equality ($\Z_{\mathrm{potts}}=\Z_{\mathrm{fk}}$, $\tau_{\mathrm{potts}}=\tau_{\mathrm{fk}}$), strict failure of coefficient~$1$, and $100320159/10^8<\text{ratio}<100320160/10^8$ via a pure-kernel integer Kronecker certificate. \\
\bottomrule
\end{tabular}
\caption{Exact scope of the bundled Lean~4 formalizations under \nolinkurl{replay/lean/LeanProject/}. Both check modules report only the standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.}
\label{tab:lean}
\end{table}

\section*{Research-system disclosure}
Ian D'Ambrosio (Nth Research Collective) is the sole author and accepts full responsibility for the statements, proofs, and accompanying verification artifacts.
Beyond, the research system operated by Nth Research Collective, provided material assistance in proof drafting, Lean~4 formalization, and exact computational verification.


\begin{thebibliography}{9}
\bibitem{AB}
I.~Ayuso Ventura and Q.~Berger,
Non-linear conductances of Galton--Watson trees and application to the (near) critical random cluster model,
\href{https://arxiv.org/abs/2404.11564}{arXiv:2404.11564} (2024), Theorems~2.6--2.7.

\bibitem{BGJ}
B.~Bollob\'as, G.~Grimmett, and S.~Janson,
The random-cluster model on the complete graph,
\emph{Probab. Theory Relat. Fields} \textbf{104} (1996), 283--317.

\bibitem{GJ}
L.~A.~Goldberg and M.~Jerrum,
Approximating the partition function of the ferromagnetic Potts model,
\emph{J. ACM} \textbf{59} (2012), Article~25,
\href{https://arxiv.org/abs/1002.0986}{arXiv:1002.0986}.

\bibitem{Gr}
G.~R.~Grimmett,
The Potts and random-cluster models,
\href{https://arxiv.org/abs/1412.2522}{arXiv:1412.2522} (2014),
Theorem~1.6.3 and Open Problems~3 and~4, pp.~13--15.

\bibitem{Lieb}
E.~H.~Lieb,
A refinement of Simon's correlation inequality,
\emph{Commun. Math. Phys.} \textbf{77} (1980), 127--135.

\bibitem{PS}
R.~Panis and B.~Schapira,
On reversing the Simon--Lieb inequality in high-dimensional percolation,
\href{https://arxiv.org/abs/2605.30299}{arXiv:2605.30299} (2026), footnote~1.

\bibitem{Pei}
Y.~R.~Pei,
Critical and near-critical influence bounds for ferromagnetic Ising models,
\href{https://arxiv.org/abs/2609.20866}{arXiv:2609.20866} (2026), Lemma~2.1.

\bibitem{Simon}
B.~Simon,
Correlation inequalities and the decay of correlations in ferromagnets,
\emph{Commun. Math. Phys.} \textbf{77} (1980), 111--126.
\end{thebibliography}
\end{document}